\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}

\newcommand{\ML}{M^{L}}
\title{The Exact Value of $\ML(6)$ for Local Identifying Codes in the 6-Cube}
\author{Travis Scheidl}
\date{12 December 2026}
\begin{document}
\maketitle

\begin{abstract}
We determine the minimum size $\ML(6)$ of a local identifying code in the
binary 6-cube $Q_6$. An explicit code with 14 words shows $\ML(6)\le 14$.
For the lower bound, the statement that a local identifying code with at
most 13 words exists is encoded as a CNF formula; CaDiCaL refutes the
formula and emits a DRAT proof, every addition step of which is verified
to be RUP by an independent checker, and which is also accepted by the
standard DRAT checker \texttt{drat-trim}. Hence no such code exists and
$\ML(6)=14$. The encoding is calibrated against the known values
$\ML(n)=2,4,6,8$ for $n=2,3,4,5$. All code, instances, logs, and the proof
certificate accompany this note in a hashed supplementary package
(Zenodo DOI \href{https://doi.org/10.5281/zenodo.25136324}{10.5281/zenodo.25136324}).
\end{abstract}

\section{Introduction}
Herva, Laihonen and Lehtil\"a introduced local identifying codes and studied
their optima in binary hypercubes \cite{HLL}. For a graph $G$ and
$C\subseteq V(G)$, write $I_C(u)=N[u]\cap C$ for the closed neighbourhood
of $u$. A \emph{local identifying code} is a covering code $C$ such that
$I_C(u)\ne I_C(v)$ for every adjacent pair $u,v$; non-adjacent vertices
need not be separated. Let $\ML(n)$ be the minimum size of such a code in
the $n$-cube $Q_n$. The values $\ML(2)=2$, $\ML(3)=4$, $\ML(4)=6$ and
$\ML(5)=8$ are known \cite{HLL}. For $n=6$, Table~1 of \cite{HLL} lists
$12$--$16$, and Proposition~2.9 there gives an explicit 15-code, so the
best bounds we found in the checked literature were $12\le\ML(6)\le15$.
Literature sweeps on 8, 11 and 12 December 2026 found no published exact
value in the sources checked; see the accompanying sweep record. We make
no priority claim beyond that record.

\begin{theorem}
$\ML(6)=14$.
\end{theorem}

\section{Encoding}
Introduce $x_v\in\{0,1\}$ for each vertex $v$ of $Q_n$, with $x_v=1$ iff
$v\in C$. Covering is
\begin{equation}
\sum_{v\in N[u]} x_v \ge 1 \qquad\text{for every }u. \label{eq:cover}
\end{equation}
For an edge $uv$ with $v=u+e_i$,
\[
I_C(u)\ne I_C(v)\iff C\cap\bigl(N[u]\mathbin{\triangle}N[v]\bigr)\ne\varnothing,
\]
since the two identifying sets differ exactly on the symmetric difference
of the closed neighbourhoods. Moreover
$N[u]\mathbin{\triangle}N[v]=\{u+e_j,v+e_j:j\ne i\}$, a set of $2(n-1)$
vertices, so adjacent separation is
\begin{equation}
\sum_{w\in N[u]\triangle N[v]} x_w \ge 1
\qquad\text{for every edge }uv. \label{eq:sep}
\end{equation}
Thus local identifying codes in $Q_n$ are exactly the supports of binary
vectors satisfying \eqref{eq:cover} and \eqref{eq:sep}, and $\ML(n)$ is
the minimum weight of such a vector. For $n=6$ this is 64 variables, 64
covering constraints of size 7, and 192 separation constraints of size 10.

For the CNF encoding we add $\sum_v x_v\le 13$ via the Sinz sequential
counter \cite{Sinz}. Enumerate the code variables as $x_1,\dots,x_{64}$
for the vertices $000000,\dots,111111$ in binary counting order (most
significant bit first), so $x_i$ is DIMACS variable $i$. The auxiliary
variables are $s_{i,j}$ for $1\le i\le63$ and $1\le j\le13$, numbered
$64+(i-1)\cdot13+j$ in DIMACS (variables $65$--$883$). The cardinality
clauses are exactly the following. First, for the first input,
\begin{equation*}
(\neg x_1\lor s_{1,1}),\qquad
(\neg s_{1,j})\ \text{for }2\le j\le13
\end{equation*}
(13 clauses). Next, for each middle input $2\le i\le63$,
\begin{align*}
&(\neg x_i\lor s_{i,1}),\quad (\neg s_{i-1,1}\lor s_{i,1}),\\
&(\neg x_i\lor\neg s_{i-1,j-1}\lor s_{i,j}),\quad
(\neg s_{i-1,j}\lor s_{i,j})\qquad\text{for }2\le j\le13,\\
&(\neg x_i\lor\neg s_{i-1,13}),
\end{align*}
which is $2+2\cdot12+1=27$ clauses for each of the 62 middle inputs.
Finally, for the last input, there is the single clause
$(\neg x_{64}\lor\neg s_{63,13})$. In particular the overflow clause
$(\neg x_i\lor\neg s_{i-1,13})$ occurs for \emph{every} $2\le i\le64$
(63 clauses), not only for the last input; omitting its 62 middle-input
instances would give the incorrect count $13+62\cdot26+1=1{,}626$. The
cardinality clause count is therefore
$13+62\cdot27+1=1{,}688$.

These clauses are satisfiable (over the $s_{i,j}$, for a fixed $x$)
exactly when $\sum_{i=1}^{64}x_i\le13$. If the sum is at most 13, set
$s_{i,j}$ true iff at least $j$ of $x_1,\dots,x_i$ are true; a direct
check of each family above shows every clause is satisfied (for an
overflow clause, $x_i$ and $s_{i-1,13}$ both true would already give at
least 14 true variables among $x_1,\dots,x_i$). Conversely, suppose the
clauses hold. We claim that for $1\le i\le63$ and $1\le j\le13$, if at
least $j$ of $x_1,\dots,x_i$ are true then $s_{i,j}$ is true. For
$i=1$ this is $(\neg x_1\lor s_{1,1})$ when $j=1$ and vacuous when
$j\ge2$. For $i\ge2$, either at least $j$ of $x_1,\dots,x_{i-1}$ are
true, in which case induction and the monotonicity clause
$(\neg s_{i-1,j}\lor s_{i,j})$ (with its $j=1$ instance listed
separately) force $s_{i,j}$, or exactly $j-1$ of them are true and
$x_i$ is true, in which case $(\neg x_i\lor s_{i,1})$ if $j=1$, or
induction applied to $s_{i-1,j-1}$ together with
$(\neg x_i\lor\neg s_{i-1,j-1}\lor s_{i,j})$ if $j\ge2$, forces
$s_{i,j}$. Now if $\sum_i x_i\ge14$, let $x_t$ be the fourteenth true
variable; then $t\ge14$, exactly 13 of $x_1,\dots,x_{t-1}$ are true,
so the claim (with $i=t-1\le63$) forces $s_{t-1,13}$ true, contradicting
the overflow clause $(\neg x_t\lor\neg s_{t-1,13})$, which is present
for every such $t$, including $t=64$. Hence the sum is at most 13.

The resulting CNF has $64+63\cdot13=883$ variables and
$64+192+1{,}688=1{,}944$ clauses and is satisfiable if and only if a
local identifying code in $Q_6$ with at most 13 words exists. In the
accompanying file the clauses occur in the order: covering clauses
($u$ increasing, literals in increasing variable order), separation
clauses ($u$ increasing, then flipped coordinate from least to most
significant bit, keeping $u<v$ as integers, literals increasing), then
the cardinality clauses in the order listed above. The clause pattern
was additionally validated on small cases (constructive $n=7$, $k=3$;
exhaustive over all auxiliary assignments for $n=5$, $k=2$) in the
generating script.

\section{Computation and certificate}
\paragraph{Upper bound.} The following 14 words form a local identifying
code in $Q_6$, verified directly from the definition (covering for all
64 vertices, separation for all 192 edges) by an independent verifier:
\begin{center}
\texttt{000000 000001 001001 010110 010111 011111 100001}\\
\texttt{101010 101100 101110 110111 111000 111010 111100}
\end{center}
Hence $\ML(6)\le14$, improving the explicit 15-code of \cite{HLL}.

\paragraph{Calibration.} The same encoding, solved as a mixed-integer
program (HiGHS), reproduces $\ML(n)=2,4,6,8$ for $n=2,3,4,5$, and
independent brute force from the definition agrees for $n=2,3,4$. For
$n=6$ the MILP optimum is 14 with zero gap; a second, independently
derived encoding with an explicit cardinality row confirms infeasibility
for $|C|\le13$ in the same solver. These are corroboration, not the
certificate.

\paragraph{Lower bound certificate.} CaDiCaL 1.9.5 refuted the CNF of
Section~2 (UNSAT; 1,727,667 conflicts) and emitted a DRAT proof
(3,568,366 lines; 41\,MB gzipped). A standalone checker written for this
note, sharing no code with either solver, verified that every one of the
1,811,545 added clauses is RUP with respect to the current clause set,
applied the 1,756,821 deletions, and confirmed derivation of the empty
clause: \texttt{s VERIFIED}. The checker was validated on hand tests and
60 random small CNFs. As an independent cross-check, the same CNF and
proof were verified on 12 December 2026 with the standard checker
\texttt{drat-trim} (Ubuntu package
0.0\textasciitilde git20240428.effa1dc-2): \texttt{s VERIFIED}, with
0 RAT lemmas in the core, and
a truncated proof was correctly rejected as a negative control. The
LRAT proof emitted by \texttt{drat-trim} was in turn accepted by
\texttt{lrat-check} from the same package.
Together with the 14-code, this closes the optimality certificate:
$\ML(6)\ge14$ and $\ML(6)\le14$.

\section{Disclosure and reproducibility}
This work was directed, scoped, and supervised by the human contributor,
who takes responsibility for the submission. The draft text, computation,
and code were primarily AI-generated under that direction; no AI system
is a contributor or author. The supplementary package
(Zenodo DOI \href{https://doi.org/10.5281/zenodo.25136324}{10.5281/zenodo.25136324})
contains the
generating and verifying scripts, instances, solver logs, the CNF, the
gzipped DRAT proof, the independent checker source, and a SHA-256
manifest, with exact commands and software versions recorded in its
README. Key hashes: CNF
\texttt{f1f6bfd9\ldots c016db61}; proof
\texttt{196c8c92\ldots 8b479} (full hashes in the manifest).


{\small
\begin{thebibliography}{9}
\bibitem{HLL} P.~Herva, T.~Laihonen, T.~Lehtil\"a, Optimal local
identifying and local locating-dominating codes, \emph{Fundamenta
Informaticae} 191 (2024), 351--378. arXiv:2302.13351.
\bibitem{Sinz} C.~Sinz, Towards an optimal CNF encoding of Boolean
cardinality constraints, \emph{Proc.\ CP 2005}, LNCS 3709, 827--831.
\end{thebibliography}}
\end{document}